\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}
\usepackage{booktabs}
\hypersetup{pdftitle={C19Core: Variational Dynamics, Conservation, and Controlled Long-Wave Approximation for a Reciprocal Two-Field Lattice},pdfauthor={Greg D. Partin},pdfkeywords={Lean 4; C19 lattice; variational dynamics; conservation; coarse-graining; moment closure; radial restoration; finite Sobolev bound}}
\title{C19Core: Variational Dynamics, Conservation, and Controlled Long-Wave Approximation for a Reciprocal Two-Field Lattice}
\author{Greg D. Partin\\Emergent Physics Lab\\\href{https://orcid.org/0009-0004-0327-6528}{ORCID 0009-0004-0327-6528}}
\date{January 1, 2027 \quad Version 1.2}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\pp}{\Psi}
\newcommand{\cc}{\chi}

\begin{document}
\sloppy
\maketitle
\begin{abstract}
C19Core is a reusable Lean 4 formalization of a prescribed reciprocal action on a cubic lattice carrying two complex three-component fields. The common library proves the first variation of the action, the equivalence of discrete stationarity and its centered update, exact step uniqueness and reversibility, and native matter phase-charge continuity. It also proves second-moment isotropy of the weighted stencil, a quantitative low-momentum Fourier remainder, and a conditional finite-native-time approximation of the full nonlinear vector update that retains the exterior-area interaction. These developments provide a common foundation for dependent lattice derivations without presuming their particular backgrounds or physical observations. This revision also documents an exact obstruction to mean-only coarse-graining: two histories on a periodic eight-site cube have identical previous and current block fields but different next block fields in both native rows. The accepted shared library includes polarized-amplitude differentiation and conditional two-carrier force identities. We distinguish the accepted LeanPool snapshot from later owner-repository additions and state the hypotheses and limits of the convergence and closure results. Version 1.2 adds a finite-volume energy-control criterion for the unchanged sixth-power radial well: an explicit upper bound in terms of the native weighted spring energy and constructive counterprofiles for lower even powers. The results concern mathematics of the specified action, not experimental confirmation or the identification of a physical continuum limit.
\end{abstract}

\section{Motivation and reproducible scope}
A family of formal lattice calculations should reuse its action, variation, and update rather than maintain inconsistent copies. C19Core isolates these constructions in a library that depends directly only on Mathlib; dependent projects can import the same definitions and theorem statements. Legacy namespaces preserve compatibility with existing proofs. The source examined here is the public C19Core repository at immutable commit \texttt{64cb9438989a54ba816eacbd1bc32e75e29d9a39} \cite{core}. The earlier shared Core development at \texttt{256162ba4119650411258c4776638458ad21a481} was included in merged LeanPool pull request \#1396 under the lattice-Dirac project \cite{pool1396}. Version 1.0 of this manuscript was deposited on December 25, 2026 \cite{v1}, while the consolidated update \#1520 was open. That update, which ports a standalone Core and synchronizes downstream modules, subsequently merged at \texttt{6acc232cdd46df49a5370a5660aa3910f2470c8c}, with the standalone verified project card citing owner commit \texttt{08d4e14fc0b26857a08f631224cb58794a5abeae} \cite{pool1520}. Version 1.1 retained the earlier mathematical exposition, records that acceptance, and documents the accepted mean-only closure obstruction and the two additional principal card identities omitted from version 1.0. Their owner modules are unchanged across the original paper pin, the accepted source pin, and owner snapshot \texttt{bf053bd1cef6a2f2a6c1c5777fa45fd1fb800016} \cite{ownerlatest}. This is not a claim that every later owner-repository theorem is included in LeanPool. Version 1.1 was deposited under DOI \texttt{10.5281/zenodo.25694933} \cite{v11}. Version 1.2 retains those proofs and adds the separate restoring-energy result accepted in LeanPool \#1807 \cite{pool1807}, without changing the action.

The results are conditional on the stated V3.7 action (Paper 45 v40.5). We use model units and native coordinates throughout; the mathematical mesh used in the approximation is not an independently measured physical length.

\section{Native fields and reciprocal action}
Let $I$ be a finite periodic cubic site set; at each site $i$ take $\pp_i,\cc_i\in\C^3$. A reciprocal C19 lattice has six face offsets of weight 2 and twelve edge offsets of weight 1. Its 18 directed bonds per site include both orientations of each undirected bond. Write $w_n$ for the weight at offset $n$, $\rho_{\pp,i}=\norm{\pp_i}^2$, $\rho_{\cc,i}=\norm{\cc_i}^2$, and $W_i=\cc_i\times\pp_i$; the cross product is the complex bilinear exterior-area map in its oriented three-coordinate basis. Conventions are $\chi_0=19$, $B=1$, $\kappa=19$.

The declared action is $L=T-U$, with
\begin{align}
T&=\frac12\sum_{i\in I}(\norm{\dot\pp_i}^2+\norm{\dot\cc_i}^2),\\
U&=\sum_i\left[
\frac{(\rho_{\cc,i}-19^2)^6}{4\,19^8}+
\frac12\rho_{\cc,i}\rho_{\pp,i}+
\frac14\rho_{\pp,i}^2\right]\\
&\quad+\sum_{i,n}\frac{w_n}{2\,19^2}\norm{W_{i+n}-W_i}^2
+\sum_{i,n}\frac{w_n}{2}\norm{\cc_{i+n}-\cc_i}^2.\nonumber
\end{align}
For reciprocal directed enumeration, let $G_i=\sum_n w_n(W_i-W_{i+n})$ and $H_i=\sum_nw_n(\cc_i-\cc_{i+n})$. Real-coordinate differentiation of $U$ yields
\begin{align}
\ddot\pp_i&=-(\rho_{\pp,i}+\rho_{\cc,i})\pp_i
-\frac{2}{19^2}(G_i\times\overline{\cc_i}),\\
\ddot\cc_i&=-\left[\rho_{\pp,i}
+\frac{3(\rho_{\cc,i}-19^2)^5}{19^8}\right]\cc_i
-\frac{2}{19^2}(\overline{\pp_i}\times G_i)-2H_i.
\end{align}
The cross-product orientation here agrees with the signed permutation of the native exterior-area coordinates in \texttt{FRAMEWORK.md}. Each directed pair contributes twice to the force; with a different enumeration the potential coefficients must be adjusted accordingly. The area term couples both vector fields, and the direct $\cc$ spring is a conservative spatial term, not dissipation.

\section{Variation, stationarity, and exact time step}
Theorems \texttt{LeanDirac.substrate\_action} and \texttt{LeanDirac.substrate\_action\_variation} identify the native finite action and its real-coordinate variation. A component probe extracts the force from the same potential: \texttt{LeanGauge.force\_derivative}. The centered update for the joint layer $q=(\pp,\cc)$ is
\begin{equation}
q^{m+1}=2q^m-q^{m-1}+h^2a(q^m),\qquad a(q)=-\nabla_{\R}U(q).
\end{equation}
Both rows use the same current layer. The proof \texttt{LeanEinstein.Stage1.equations\_of\_motion} establishes equivalence between stationarity of the two-step discrete action with respect to all component directions at the middle layer and its native equations, for $h\ne0$. This direction is significant: the update is derived from the prescribed action rather than supplied as a separate evolution law.

Writing $\operatorname{advance}_h(p,q)=2q-p+h^2a(q)$, one obtains $\operatorname{advance}_h(\operatorname{advance}_h(p,q),q)=p$ by cancellation. Lean checks the corresponding \texttt{advance\_reverse} and \texttt{advance\_unique} identities. The unrestricted infinite-lattice formulation uses local incident potentials instead of an infinite total action; \texttt{gradient}, \texttt{next\_step}, \texttt{unique\_step} and \texttt{unique\_run} in \texttt{Extensions/InfiniteDynamics.lean} show that a two-layer Cauchy history determines the subsequent native history with explicit local component gradients. No assertion about global finite-energy existence in physical continuum time is needed for these algebraic results.

\section{Conservation and boundary flux}
For $h\ne0$ the signed native matter phase charge on the time link from layer $s$ to layer $t$ at site $i$ is
\begin{equation}
Q_h(s,t;i)=h^{-1}\sum_{j=1}^{3}
\operatorname{Im}(\overline{s_{\pp,j}(i)}\,t_{\pp,j}(i)).
\end{equation}
For a directed bond $e$ between sites $x$ and $y$, define
\begin{equation}
J_s(e)=-\frac{w_e}{19^2}\sum_j\operatorname{Im}
(\overline{W_j(x)}W_j(y)),\qquad
D_s(i)=\sum_e(\mathbf1_{i=x}-\mathbf1_{i=y})J_s(e).
\end{equation}
This convention sums both action orientations; it is a signed model quantity. In \texttt{MatterCharge.lean}, the local phase variation gives the bond factor $(\alpha_x-\alpha_y)J_s(e)$ for real site-dependent phase direction $\alpha$. It yields a torque identity $\sum_j\operatorname{Im}(\overline{s_{\pp,j}}a_{\pp,j}(s))=-D_s(i)$. Substitution of the centered step then gives the exact local balance
\begin{equation}
\frac{Q_h(s,t;i)-Q_h(p,s;i)}h+D_s(i)=0,\qquad
t=\operatorname{advance}_h(p,s).
\end{equation}
Summing over finite sites cancels the two endpoints of every directed contribution, yielding total phase-charge conservation. These are the declarations \texttt{LeanGauge.Matter.continuity} and \texttt{LeanGauge.Matter.total\_charge}. They do not identify signed native phase charge with measured electric charge.

The coarse-graining energy module also proves a directional derivative of region energy equal to minus its outward power, using native acceleration and sharing bond energy between endpoints. Its centered discrete energy balance includes an explicit work-defect term. Thus the continuous-time Hamiltonian derivative and exact discrete phase conservation must not be conflated with exact finite-step conservation of the ordinary Hamiltonian.

\section{Stencil isotropy and spatial error}
The offsets satisfy
\begin{equation}
\sum_n w_n=24,\qquad \sum_n w_n n_a=0,\qquad
\sum_nw_n n_an_b=12\delta_{ab}.
\end{equation}
For example the two faces normal to a given axis contribute 4 to the diagonal entry and the eight edge offsets with nonzero coordinate add 8; reflection cancels mixed terms. Lean establishes these identities in \texttt{Extensions/Stencil.lean}. For dimensionless momentum $k$, the nonnegative transport symbol is
\begin{align}
\lambda(k)&=\sum_n w_n\left|1-e^{\mathrm i k\cdot n}\right|^2
=\sum_n 2w_n(1-\cos(k\cdot n))\\
&=12\norm{k}^2+\mathcal R(k).
\end{align}
The declaration \texttt{c19\_symbol\_exact\_quadratic\_plus\_remainder} provides the exact quadratic decomposition. If $|k_a|\le r$ for each coordinate, $r\ge0$, and $2r\le1$, then \texttt{c19\_spatial\_remainder\_bound} gives $|\mathcal R(k)|\le40r^4$. Consequently the long-wave coefficient is 12, with corresponding model speed $\sqrt{12}$ for the relevant linear branch. The error estimate is a low-momentum bound, not rotational or Lorentz invariance at arbitrary spacing and momentum.

\section{Nonlinear long-wave approximation with active area}
The owner repository extends the shared machinery to full complex vector fields. In native coordinates set $X=\varepsilon i$ and retain a bounded native time interval. With $J_u$ the real-inner-product adjoint of exterior multiplication by $u$, write $q=(p,c)$, the channel pair $A(q)=(c\wedge p,c)$, and
\begin{align}
\mathcal D_{19} f(i)&=\sum_n 2w_n[f(i+n)-f(i)],\\
\mathcal T_q(d_W,d_c)&=(J_c d_W/19^2,-J_p d_W/19^2+d_c).
\end{align}
The exact vector force is local force plus $\mathcal T_q(\mathcal D_{19}A(q))$; this is the content of \texttt{native\_vector\_force} and \texttt{native\_vector\_step}. The opposite sign of the second adjoint follows by differentiating the two slots of the wedge. In the sampled smooth reference, let $H$ be the Hessian of the two channels and assume the symmetric neighbor residual
\begin{equation}
\norm{f(i+n)+f(i-n)-2f(i)-\varepsilon^2 H_i[n,n]}
\le M_x\varepsilon^4
\end{equation}
at every site and offset. Opposite-direction pairing and the second moment yield
\begin{equation}
\norm{\mathcal D_{19}f(i)-12\varepsilon^2\operatorname{tr}H_i}
\le24M_x\varepsilon^4.
\end{equation}
For a bound $M\ge0$ on the joint vector layer in the formal maximum norm, the response estimate is
\begin{equation}
\norm{a(q)-a_{\mathrm{eff}}(q,H)}\le
(1+2M/19^2)\,24M_x\varepsilon^4.
\end{equation}
This is \texttt{full\_spatial\_consistency} in \texttt{AreaLongWave.lean}. In smooth-profile notation, the effective first spatial correction gives
\begin{align}
p_{tt}&=-(\rho_p+\rho_c)p
+\frac{12\varepsilon^2}{19^2}J_c(\Delta_X(c\wedge p)),\\
c_{tt}&=-\left[\rho_p+
3(\rho_c-19^2)^5/19^8\right]c\\
&\quad-\frac{12\varepsilon^2}{19^2}J_p(\Delta_X(c\wedge p))
+12\varepsilon^2\Delta_X c.\nonumber
\end{align}
In the collinear sector the wedge vanishes, but the direct live-$c$ spring remains. The strict fixed-native-time force limit as $\varepsilon\to0$ retains local terms, not the retained spatial correction.

If the centered temporal defect of the reference is at most $M_t h^2$, the residual is
\begin{equation}
R(\varepsilon,h)=M_t h^2+(1+2M/19^2)24M_x\varepsilon^4.
\end{equation}
The full convergence declaration \texttt{full\_vector\_convergence} assumes $M\ge1$, $0<h\le1$, nonnegative Taylor constants, exact matching of the two initial layers, the native recurrence, a reference magnitude at most $M-1$ on the comparison layers, the stated channel and time defects, and an accumulated centered error at most 1 on the horizon. The one-unit slack allows a stability bootstrap. A Lipschitz constant $L\ge0$ on the amplitude ball is obtained from a fixed-size patch and does not grow with the number of lattice sites.

The estimate compares joint centered phase states including staggered velocity. For $nh\le T$ and $h\le\varepsilon^2$, the theorem \texttt{full\_vector\_rate} bounds the zero-initial-error envelope by
\begin{equation}
e^{(1+2L)T}\,2T\Big[M_t+(1+2M/19^2)24M_x\Big]\varepsilon^4.
\end{equation}
A block mean cannot amplify the maximum position error (\texttt{vector\_block\_error}). The constants and hypotheses are substantive: this is neither global-time convergence nor a proof of a nontrivial continuum on a dynamically calibrated physical clock and ruler. The spatial terms are the first correction to the strict local limit. The Lean proof covers conditional estimates with independently bounded reference defects; it does not establish existence of arbitrary smooth reference solutions.

\section{An exact obstruction to mean-only coarse-graining}
The bound on block readout error above does not establish that the cell means alone determine their own evolution. The accepted \texttt{CoarseGraining/Closure.lean} formalization supplies a counterexample in the original nonlinear equations. This is an exact finite periodic statement and does not invoke the long-wave Taylor or small-time assumptions of the convergence certificate.

Restrict the two fields to the same real director $e_0$, so $\pp_i=p_i e_0$ and $\cc_i=c e_0$, with real $p_i,c$ and spatially constant $c$. At the previous layer let the amplitudes be $p_i^-$ and $c^-$, also with uniform regulator. The exterior area vanishes and the regulator differences vanish in the current layer. The theorem \texttt{axial\_gradient} verifies that the native site gradient reduces to the on-site gradient on this sector; no extra approximation of the bonds is imposed. For any nonempty block, let $m_k$ denote its arithmetic mean of $p_i^k$, and $m^-_1$ the mean of $p_i^-$. The exact centered block identities (\texttt{axial\_centered\_moments}) are
\begin{align}
\overline p^+ &= 2m_1-m^-_1-h^2(c^2m_1+m_3),\label{mean-p}\\
\overline c^+ &= 2c-c^- -h^2c\left(m_2+\frac{3(c^2-19^2)^5}{19^8}\right).\label{mean-c}
\end{align}
The bar in (\ref{mean-p})--(\ref{mean-c}) denotes the arithmetic average of the real axial component, not a complex conjugate. The theorem holds for the defined block partition on finite sites, real amplitudes, arbitrary directed bond data, and real step $h$. The counterexample below uses the actual periodic C19 geometry.

Let the block be the entire $2\times2\times2$ periodic lattice, so its volume is 8. Set $c^-=c=19$ in both preparations and repeat the corresponding matter layer as both previous and current data. Preparation A has $p_i=1$ at every site. Preparation B has $p_i=0$ on the four sites with first coordinate zero, and $p_i=2$ on the remaining four. Their full previous and current block-field vectors agree, but their higher moments do not:
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Preparation & $m_1$ & $m_2$ & $m_3$\\
\midrule
A: uniform $1$ & $1$ & $1$ & $1$\\
B: half $0$, half $2$ & $1$ & $2$ & $4$\\
\bottomrule
\end{tabular}
\end{center}
Here $c^2=361$ and the density-well term is zero. The exact identities \texttt{split\_moment},\allowbreak\ \texttt{equal\_initial\_block\_fields} and \texttt{axial\_one\_step} yield
\begin{align*}
\overline p^+_{A}&=1-362h^2,&\quad \overline c^+_{A}&=19-19h^2,\\
\overline p^+_{B}&=1-365h^2,&\quad \overline c^+_{B}&=19-38h^2.
\end{align*}
In particular, taking B minus A,
\begin{equation}
\boxed{\overline p^+_{B}-\overline p^+_{A}=-3h^2,\qquad
\overline c^+_{B}-\overline c^+_{A}=-19h^2.}
\label{mean-gap}
\end{equation}
These displayed differences are direct algebraic evaluations of the verified moment formulas. For every real $h\ne0$ the compiled declaration \texttt{means\_do\_not\_close} proves that identical block inputs produce distinct next axial components in both fields. Its companion \texttt{no\_exact\_average\_step} states that no function from the two previous/current whole-block field states to the next whole-block field state can reproduce the native centered update for \emph{all} microscopic histories on this periodic lattice. If such a function existed, it would give equal outputs on the identical inputs of A and B, contradicting (\ref{mean-gap}). The two-time data are admissible inputs of the native step; the proof does not claim that both are equilibria.

The reason is the nonlinearity: averages of $p^2$ and $p^3$ are needed in addition to the average of $p$. This obstruction does not rule out approximate mean equations under controlled regularity assumptions, closure with richer observables, special invariant families, or additional history information. Nor do these moment identities establish a closed evolution law for the second and third moments themselves. The result narrows what can be claimed from the positive block-error and finite-time convergence bounds; it does not contradict them.

\section{Additional accepted sector identities}
The merged project card also lists two principal sector identities that were not described explicitly in version 1.0. In the polarized sector $\pp=(a,0,0)$, $\cc=(0,b,c)$, where $a,b,c$ are complex site amplitudes, \texttt{polarized\_native\_step\_derivative} differentiates the actual centered step in the real perturbation parameter $t$. It assumes existence of the specified component derivatives at $t$ for \emph{both} input layers on the finite lattice. Each of the three retained components has derivative
\[
\delta q^+=2\delta q-\delta q^-+h^2\delta a(q),
\]
where $\delta a(q)$ is the corresponding explicitly derived polarized force variation in \texttt{AmplitudeTangent.lean}. This is an exact tangent identity, not a finite-amplitude approximation error or proof of stability.

For a separate two-carrier ansatz, let $u_i\in\C$ satisfy $|u_i|=1$ at all sites and let the native scalar stencil $\mathcal S$ have $\mathcal S u=-\ell u$ and $\mathcal S(u^2)=-d u^2$ for real rates $\ell,d$. Write
\[
\pp_i=(A u_i,0,0),\qquad \cc_i=(0,B_1u_i,C_1\overline u_i),
\]
with constant complex amplitudes $A,B_1,C_1$ (the amplitude $B_1$ is distinct from the action's equal-inertia coefficient $B=1$). Put $P=|A|^2$, $b=|B_1|^2$, $s=b+|C_1|^2$, and $w(s)=3(s-361)^5/19^8$. The declaration \texttt{twoChi\_vector\_force} in \texttt{TwoChiWave.lean} reduces the native acceleration to the same ansatz with amplitudes multiplied by the negatives of the respective rates
\[
P+s+bd/361,\qquad P+w(s)+\ell+Pd/361,\qquad P+w(s)+\ell.
\]
Both regulator components belong to the same evolving vector. The eigenfunction and unit-modulus hypotheses are explicit; the theorem does not identify the carriers with empirically calibrated particles or clocks, or guarantee those hypotheses for general inhomogeneous data.

\section{Finite-volume restoring-energy selection}
The radial restoration in the action is already of sixth power in the density mismatch. To assess that choice independently, consider the normalized comparison family, with even integer $p\ge2$,
\[
 V_p(\rho)=\frac{19^4}{4}\left(\frac{\rho-361}{361}\right)^p.
\]
Its member $p=6$ is exactly the declared native radial well, while other $p$ are mathematical comparison models only. The directed weighted substrate spring is unchanged. The finite-cube theorems below are in \texttt{RestoringEnergySelection.lean}, under namespace \texttt{C19Core.SixthOrderNative}, in the accepted source \cite{restoreowner,pool1807}.

Let $u$ be real on the cyclic cube $I=(\mathbb Z/(N+1)\mathbb Z)^3$, and impose one zero coordinate plane in each direction,
\[
 u(0,y,z)=u(x,0,z)=u(x,y,0)=0.
\]
Take the empty-matter aligned field $\pp=0$, $\cc=(19-u,0,0)$. Its actual native spring energy is
\[
 E_s(u)=\frac12\sum_{i\in I,n} w_n\,|u_{i+n}-u_i|^2.
\]
Both bond orientations, six face directions with weight 2 and twelve edge directions with weight 1, are included. The theorem \texttt{native\_spring\_sobolev} establishes the size-independent finite-cube inequality
\[
 \sum_{i\in I}|u_i|^6\le512 E_s(u)^3.
\]
The proof telescopes cyclic lines from the respective zero planes and combines the three directional estimates using finite Cauchy--Schwarz and a Loomis--Whitney-type inequality. The nonnegative edge contributions are retained in $E_s$. This is a finite-volume inequality without a continuum approximation.

For $0\le u_i\le1$, the density is $(19-u_i)^2$ and the absolute mismatch is $u_i(38-u_i)\le38u_i$. Thus
\[
 V_6((19-u_i)^2)\le \frac{16}{361}u_i^6.
\]
The verified declaration \texttt{native\_radial6\_spring\_bound} combines these two estimates to give
\begin{equation}
 \sum_{i\in I}V_6(\rho_{\cc,i})\le \frac{8192}{361} E_s(u)^3.
\label{eq:restoring-bound}
\end{equation}
The restriction $0\le u\le1$ is essential to the statement as presented; the theorem is not for arbitrary complex-vector disturbances.

There are explicit lower-power obstructions. For each integer $m\ge1$, let a three-dimensional product tent on a finite cyclic cube have radius $R=m^8$ and amplitude $a=m^{-5}$. Write its real profile as $u_m$. Use both the aligned field $\cc=(19-u_m,0,0)$ and a transverse field $\cc=(19,u_m,0)$, with $\pp=0$ in each case. Each of their actual directed native spring totals is $a^2 R(16+8/R^2)$ and is at most $24/m^2$. The verified declaration \texttt{full\_tent\_obstruction} proves simultaneously that
\begin{align*}
 \sum_i V_2(361+u_{m,i}^2)&\ge \frac{2}{125}m^4,\\
 \sum_i V_4((19-u_{m,i})^2)&\ge \frac{37^4}{4\,19^4}\frac{8}{125}m^4.
\end{align*}
Thus alternative restoring-energy totals can grow without bound on these increasing finite cubes even as the corresponding spring totals tend to zero. These explicit profiles disprove a uniform small-spring control criterion for the indicated lower-power models; they do not invalidate those models on smaller admissible domains.

On the aligned near-vacuum domain of equation~\eqref{eq:restoring-bound}, $|(\rho_{\cc}-361)/361|\le37/361<1$. Hence, by the elementary pointwise comparison of powers, all even $p\ge6$ satisfy $V_p\le V_6$ there and admit the same upper bound. This last comparison is an immediate mathematical consequence of the displayed formulas, rather than a fourth claimed principal Lean declaration. For a selection criterion that requires control of near-vacuum radial energies by spring energies and includes both types of test profiles, two and four fail the indicated tests. Six is the smallest even candidate surviving those tests, and the explicit upper bound is proved on the aligned domain; a uniform upper bound on a broader vector domain is not asserted here. It is not an exponent uniquely forced by counting cube faces or field components. The result is an independent mathematical justification for the existing choice given this criterion; it is not a derivation of the entire action from geometry. It does not yet give the full infinite-lattice completion theorem for coupled complex fields, require this criterion physically, or establish experimental validity.

\section{Proof inventory and independent reproduction}
The following map identifies representative declarations in the pinned native source; existing namespaces are retained for compatibility. In the table, CG denotes Extensions/CoarseGraining.
\begin{center}
\begin{tabular}{@{}p{0.32\linewidth}p{0.60\linewidth}@{}}
\toprule
Module & Representative declaration(s) / purpose\\
\midrule
Action, Variation & \texttt{substrate\_action\_variation}: exact first variation\\
Force, Step & \texttt{force\_derivative}, \texttt{advance\_reverse}, \texttt{advance\_unique}\\
Stationarity & \texttt{equations\_of\_motion}: middle-layer stationarity\\
MatterCharge & \texttt{continuity}, \texttt{total\_charge}\\
Extensions/Stencil & \texttt{c19\_second\_moment\_isotropic}, \texttt{c19\_spatial\_remainder\_bound}\\
CG/AreaLongWave & \texttt{native\_vector\_step}, \texttt{full\_spatial\_consistency}\\
CG/AreaConvergence & \texttt{full\_vector\_convergence}, \texttt{full\_vector\_rate}\\
CG/EnergyBalance & \texttt{region\_energy\_hasDerivAt}, \texttt{region\_centered\_energy\_balance}\\
CG/Closure & \texttt{axial\_centered\_moments}, \texttt{means\_do\_not\_close}, \texttt{no\_exact\_average\_step}\\
CG/AmplitudeTangent & \texttt{polarized\_native\_step\_derivative}\\
CG/TwoChiWave & \texttt{twoChi\_vector\_force}\\
RestoringEnergySelection & \texttt{native\_spring\_sobolev},\newline \texttt{native\_radial6\_spring\_bound},\newline \texttt{full\_tent\_obstruction}\\
\bottomrule
\end{tabular}
\end{center}

The native build pins Lean \texttt{v4.36.0} and Mathlib commit \texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}. From a clean checkout, with elan and Python 3.10 or newer, reproduce using:
\begin{verbatim}
git clone https://github.com/gpartin/C19Core.git
cd C19Core
git checkout 64cb9438989a54ba816eacbd1bc32e75e29d9a39
lake exe cache get
python verify.py
\end{verbatim}
The verifier builds the local modules and audits compiled declarations for module coverage and axiom dependencies, permitting only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound} among foundational axioms. \texttt{Audit.lean} explicitly checks the native structures, historical action agreement and representative extensions. The public owner-repository Lean verification workflow for the original pinned head reported success \cite{ci}. The new coarse-graining sections use modules unchanged at the accepted owner snapshot and at the current owner snapshot (whose public Lean verification run 52139896188 also passed \cite{ownerlatest}). The accepted LeanPool version of \texttt{Closure.lean} includes the same theorem statements, with import, documentation, and proof-script adaptations; it is part of the standalone Core at the merged revision. Later shared vacuum and axis-moment interfaces in the owner repository are not claimed as new results here. This manuscript reports those existing verification results; it does not substitute a fresh independent build for them. The additional version-1.2 results use a later immutable owner source (Lean 4.37.0, Mathlib pin \texttt{b19a33db3379b26e9dd8e640ee93c4f0548fca0a}), with owner verification run 53042575725, and the accepted LeanPool merge \texttt{87087d9af012646bc893b11bcf58bed93cde40da} \cite{restoreowner,pool1807}. The same reproduction procedure, substituting the new owner pin for the historical checkout, verifies the additional module; the original pin and its historical toolchain remain valid for reproduction of the earlier paper. The later owner parity PR \#16 preserves the theorem statements. The numerical replay programs in \texttt{research/} are optional diagnostics and not premises of the Lean theorem certificates.

\section{Limits and conclusion}
C19Core provides a single reusable action-to-update formal chain, exact native conservation identities, and controlled long-wave approximation where the hypotheses of the estimates are met. It does not derive the assumed microscopic action without premises, establish physical units or empirical predictions, prove that lattice dynamics is the dynamics of our universe, or demonstrate exact finite-spacing Lorentz symmetry. Downstream statements about particles, clocks, and observed fields require separate constructions and hypothesis checks. The exact mean-only obstruction excludes universal autonomous evolution of just the two block means, but preserves the possibility of richer or approximate closures. The new conditional finite-cube energy-selection result does not establish universal uniqueness of the sixth power. The accepted LeanPool integration and current owner source remain distinct evidence; no additional empirical claim follows from acceptance.

\section*{Acknowledgments and AI disclosure}
This is human-directed research by Greg D. Partin with AI-assisted Lean implementation, refactoring, auditing and manuscript preparation. Historical source namespaces and original notices from LeanDiracDerivation, C19FieldSectors and LeanGaugeDerivation are retained in C19Core's \texttt{NOTICE.md} and \texttt{licenses/}. LeanPool contributors' changes and attribution are documented in their project history. Code is available under the repository's applicable MIT notices. This manuscript is a research preprint. Copyright (c) 2026 Greg D. Partin. The manuscript alone is licensed under the Creative Commons Attribution-NonCommercial-NoDerivatives 4.0 International license (CC BY-NC-ND 4.0), \url{https://creativecommons.org/licenses/by-nc-nd/4.0/}. This does not change the code license.

\end{document}